\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\tv}{\operatorname{TV}}
\newcommand{\Ex}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\JC}{Jukes--Cantor}
\hypersetup{
  pdftitle={Absolute fast convergence of continuous phylogenetic likelihood},
  pdfauthor={Formal Phylogenetics},
  pdfsubject={Sample size for maximum likelihood reconstruction of an evolutionary tree},
  pdfkeywords={phylogeny, maximum likelihood, absolute fast convergence, consensus}
}

\title[Continuous phylogenetic likelihood]{Absolute fast convergence of
continuous phylogenetic likelihood}
\author{Formal Phylogenetics}
\date{}

\begin{document}
\begin{abstract}
Warnow asked whether maximum likelihood can recover the unrooted
tree with high probability from sequences of length polynomial in
the number of species.
We prove that it can for binary Jukes--Cantor trees with true branch
lengths bounded above and away from zero by fixed constants.
The likelihood search ranges over all positive real lengths
without knowing either bound.

On each side of a true branch we connect the species by pairs with
short paths. Any tree missing that branch must disagree on a quartet
formed by two such pairs. Rounding up and renormalizing the
transition probabilities bounds the likelihood of all these
competitors at once.

We extend the guarantee to long branches even when others
are arbitrarily short. At a multifurcation, sampling noise can
favor a spurious resolution. We show how to recover the tree by
keeping only splits shared by all nearly optimal topologies, and
determine exactly which tolerances work at fixed tree size.
\end{abstract}

\maketitle
\section{Introduction}\label{sec:intro}

\subsection{The question}
A phylogenetic tree describes the evolutionary relationships among
species. Removing one of its branches divides the species into two
groups. The resulting bipartitions, or splits, determine the unrooted
tree. An alignment gives repeated observations at its leaves. How
many independent sites does maximum likelihood need to recover the
splits when the number of species grows?

Warnow~\cite[Definition 2, p.~99, and \S6.5.2.2, p.~127]{warnow}
asked in 2013 whether maximum likelihood is \emph{absolute fast
converging}. Fix $0<f\le g<\infty$ and $0<\varepsilon<1$. The
requirement is success probability greater than $1-\varepsilon$ for
every tree on $n$ leaves with lengths in $[f,g]$, whenever the number
of sites exceeds a polynomial in $n$. The polynomial may use
$f,g,\varepsilon$. The method receives none of them. The target is
the unrooted topology alone.

We use the binary convention for this question. Warnow's definition
specifies the length bounds and target without separately specifying
the vertex degrees. Her account of the Jukes--Cantor model and
likelihood in~\cite{warnowJC} explicitly uses rooted binary trees
and a supremum over substitution probabilities. The distinction
matters when several species diverge at a single vertex. We treat
that case separately.

\subsection{The answer}
The polynomial guarantee holds even when competitors may fit
arbitrarily short or long branches.

For a law $P$ of one site and an alignment $x=(x_1,\ldots,x_k)$, write
$L_P(x)=\prod_{i=1}^k P(x_i)$. The score of a topology is the
supremum of $L_Q(x)$ over its fitted laws $Q$. Observations are
independent and identically distributed. The \JC{} model uses
a uniform root nucleotide. An edge of length $t$ transmits its
parent's state with probability $e^{-4t/3}$ and otherwise redraws
uniformly. Length is measured in expected substitutions per site.

\begin{mainanswer}\label{main}
For binary \JC{} trees, exact maximum likelihood over unrestricted
positive real lengths is absolute fast converging. For every
$f,g,\varepsilon$ as above there is a polynomial $p$ such that
for all $n$ and all $k\ge p(n)$, with probability greater than
$1-\varepsilon$ every maximizing topology is the true unrooted
topology, uniformly for true lengths in $[f,g]$.
\end{mainanswer}

Thus arbitrary tie breaking is allowed. A topology score is defined
even when a best length vector does not exist. Passing to zero or
infinite lengths by continuity gives the same supremum. The sample
bound gives no algorithm for carrying out the search in polynomial
time.

\subsection{Extensions}
One short branch can be hard to distinguish from a multifurcation.
Does it prevent recovery of its neighbors?
For an unrooted tree we allow all internal degrees at least three.
Call an internal edge \emph{long} if its length is at least a fixed
$t>0$. This threshold is used to assess the result.

\begin{extension}[Individual branches, Section~\ref{sec:branches}]\label{ext:branches}
Suppose the true topology is among the candidates and the true
\JC{} lengths are at most $g$. For every
$t>0$ and $0<\varepsilon<1$, a polynomial number of sites suffices
for every maximizing topology to contain every long split with
probability greater than $1-\varepsilon$, without a lower bound on
any other length.

More generally, the same conclusion holds for the general Markov
model with a fixed number of states, with all paralinear lengths at most
$g$ and a fixed positive lower bound on true leaf state probabilities.
All true vertex marginals are positive and all true edge joint
matrices are nonsingular. The fit may use arbitrary stochastic
matrices, or any subfamily containing the true law on the true
topology in its closure.
\end{extension}

A split is long when its edge is long. For exact recovery at
multifurcations we must also exclude spurious splits. Include
unresolved topologies in the search. For $W\ge0$ keep every
topology whose score is at least $e^{-W}$ times the best score.
Their \emph{strict consensus} consists of the splits they all share.
These splits form a tree obtained by edge contractions in any retained
tree. Write $C$ for the number of candidate topologies, $r$ for the
number of states, and $J=1+r(2n-3)$.

\begin{extension}[Multifurcations, Section~\ref{sec:consensus}]\label{ext:consensus}
With the assumptions of Theorem~\ref{ext:branches}, set
\begin{equation}\label{eq:window}
 W=Jr+\log\bigl(kC(k+1)^{Jr}\bigr).
\end{equation}
There is a polynomial $p$ such that whenever $k\ge p(n)$ the
strict consensus contains all long splits and no false split with
probability greater than $1-\varepsilon$.
\end{extension}

Thus the consensus recovers the exact topology if all existing
internal lengths are bounded below by a positive constant.
It uses only the topology scores and known dimensions. For a
fixed number of species we can say exactly how much latitude
the rule needs.

\begin{extension}[Consistent tolerances, Section~\ref{sec:exact}]\label{ext:exact}
Fix $n\ge4$ and a deterministic sequence $W_k\ge0$. Search all
unrooted topologies on $n$ leaves by \JC{} likelihood over positive
finite lengths. The strict consensus with tolerance $W_k$ recovers
the true topology with probability tending to one at every fixed
\JC{} tree with positive finite lengths if and only if
\[
 W_k\longrightarrow\infty\quad\text{and}\quad W_k/k\longrightarrow0 .
\]
Divergence is necessary at every multifurcating tree.
At a star it suffices.
\end{extension}

In particular, if the question includes genuinely multifurcating
trees, exact likelihood fails at each of them, even with ties
resolved in favor of the truth. At tolerance zero there is positive probability, bounded
away from zero as $k$ grows, that every maximizing tree contains
the same false split.

\subsection{Prior work}
Erd\H{o}s, Steel, Sz\'ekely and Warnow~\cite{essw} used nearby
representative leaves to recover a tree from short quartets.
Gronau, Moran and Snir~\cite{gms} studied reliable recovery of
long edges in the presence of very short ones.
Dinh, Ho, Suchard and Matsen~\cite[Lemmas 6.2--6.4 and Theorems
6.2--6.3]{dinh} obtained short-quartet separation and sample
guarantees for regularized likelihood. Their fitting domain uses
a known upper length bound and a known positive lower bound on
pendant lengths. Their concentration and separation estimates
also apply to ordinary likelihood on that domain.

Roch and Sly~\cite[Theorem 1 and \S2.3]{rs} proved polynomial sample
bounds for likelihood in a bounded grid model, and logarithmic bounds
in the short-branch regime. They treat the two-state symmetric case
and discuss the extension to more states. The mesh can be inverse
polynomial in the polynomial regime. Both truth and fit lie on
the specified grid. Zhang, Rao and Warnow~\cite{zrw} and Le et
al.~\cite[\S3.1]{le} describe exact likelihood as absolute fast
converging and cite Roch and Sly. The issue addressed here is
uniform control when the true lengths are continuous and the
fitted lengths unrestricted.

Paralinear distances use determinants of joint distributions at
pairs of leaves~\cite{lake,lockhart}. We apply the determinant
identities directly to fitted trees, including singular ones.
Our finite approximation to the search uses the normalized
rounding argument of Tang et al.~\cite[Appendix C]{tang} for
hidden-state models.

Likelihood at a zero internal length is a boundary problem, as in
Ota et al.~\cite{ota}. Zhang, Dinh and Matsen~\cite{lasso} study
edge collapse on a fixed topology using adaptive penalties.
Consensus among high-likelihood trees has a long history
\cite{jermiin,whidden}. Theorem~\ref{ext:consensus} supplies
a tolerance with a uniform guarantee over the whole topology
search. Theorem~\ref{ext:exact} gives both obstructions to
consistency for fixed tree size.

\subsection{Proof strategy}
We test one split at a time. Distant species on the same
side can be connected by a chain of short paths. If a competing
tree breaks the split, two links on opposite sides must disagree
with that tree. Although the distance \emph{between} the links can
be large, only the paths \emph{within} them need be short. This
keeps the statistical separation inverse polynomial.

A rounded Markov tree dominates a candidate pointwise up to a
controlled factor. It stays on the same topology, so the same
test excludes it. A finite union bound then controls even a
supremum over unbounded lengths. Applied without a separation
requirement, the rounding argument also bounds how much fitting
can improve on the generating law.

The obstruction at a multifurcation comes from inserting a branch of length
of order $1/\sqrt k$. A typical sample from this slightly resolved
tree can make every topology missing its split look much worse.
A second-moment bound shows that such samples still have positive
probability, uniformly in $k$, under the unresolved tree.

\section{Proof of the main theorem}\label{sec:proof}

\subsection{Fitted trees and site laws}
For a fixed number $r\ge2$ of states the general Markov model chooses a
root law and a stochastic matrix on each directed edge, with
independent transitions given the parental states. It includes zero
entries and singular matrices. A general Markov law can be rooted
at any vertex by reversing conditional probabilities along a path.
Rows at states of zero marginal mass are immaterial. To see this
for one reversal, multiply the new root law by the reverse transition.
The product is the joint probability on the reversed edge, just as
in the original factorization.

For the statistical bounds take $k\ge1$, $n\ge4$ and a finite set of $C\ge1$
topologies. A topology is unrooted, with labelled leaves and no
vertices of degree two. Thus $C\le(2n)^{2n}$. Indeed, at most $2n-2$
vertices are needed by the degree sum. Number the leaves first and
encode the remaining vertices, an arbitrary root and all parents
by a list, allowing separate symbols for the root and unused slots.

Each candidate has a nonempty family of fitted laws on that
topology. Write $\tv(P,Q)=\tfrac12\sum_x|P(x)-Q(x)|$ for total
variation distance on the finite set of site patterns.
All logarithms are natural unless a base is indicated.

\subsection{A split seen from its two sides}

A split is the bipartition of the leaves obtained by deleting an edge.
The split system records both sides of each split. Two splits are
compatible if one of the four intersections of their sides is empty.
All splits of a tree are pairwise compatible. A tree displays $ab\mid cd$
if one of its splits separates $a,b$ from $c,d$. A link is a pair of
distinct leaves. Links connect a set if every proper nonempty subset
has a link to its complement in the set.

\begin{lemma}\label{lem:links}
Let $A\mid A^c$ be a bipartition with at least two leaves on each side.
Take links connecting $A$ and links connecting $A^c$. If a tree displays
$ab\mid cd$ for every link $ab$ in $A$ and every link $cd$ in $A^c$,
it contains the split $A\mid A^c$.
\end{lemma}
\begin{proof}
Fix $cd$. Every link of $A$ belongs to a side of the tree missing
$\{c,d\}$. Intersecting sides that miss a common leaf are nested
by compatibility. A maximal such side meeting $A$ contains all of $A$.
Otherwise a link across its boundary would give a strictly larger side.
Thus each link $cd$ on the other side belongs to a side disjoint from
$A$. Repeating the same argument gives a side containing $A^c$ and
disjoint from $A$, as required.
\end{proof}

\subsection{The quartet test}

For a site law $P$ let $F_{ab}(P)$ be the joint probability matrix of
leaves $a,b$ and put $D_{ab}(P)=|\det F_{ab}(P)|$.
For any laws $P,Q$,
\begin{equation}\label{eq:perturb}
 |D_{ab}(P)-D_{ab}(Q)|\le 2\tv(P,Q).
\end{equation}
Indeed the entrywise $\ell_1$ error can only decrease under
marginalization. Replace the columns of the matrix one at a time.
The determinant change at a step is a determinant with one difference
column. Its absolute value is bounded by the product of column
$\ell_1$ norms by expansion in permutations. The other columns have
norms at most one.

\begin{lemma}\label{lem:gap}
Suppose $P$ has four arm factors $w_a,w_b,w_c,w_d\ge s>0$ with
$D_{ab}(P)=w_aw_b$, $D_{cd}(P)=w_cw_d$ and
$D_{ij}(P)\le u w_iw_j$ for $i\in\{a,b\}$, $j\in\{c,d\}$, where
$0\le u<1$. If a general Markov law $Q$ is fitted on a tree that
does not display $ab\mid cd$, then
\[
 \tv(P,Q)\ge\delta,\qquad \delta=s^2(1-u)/4.
\]
\end{lemma}
\begin{proof}
Interchange $c,d$ if needed so that the competing quartet has
split $ac\mid bd$ or is a star. Write $M$ for the joint law at
the two ends of its central path, using a single vertex twice for
a star. Conditional independence gives
$F_{ij}(Q)=U_i^{\mathsf T} M U_j$ for $i\in\{a,c\}$,
$j\in\{b,d\}$, with $U_i$ the conditional transition to leaf $i$.
Conditional rows on null states may be chosen arbitrarily. Thus
\begin{equation}\label{eq:cross}
 D_{ab}(Q)D_{cd}(Q)=D_{ad}(Q)D_{cb}(Q)
\end{equation}
even for singular parameters. Divide each factor $D_{ij}$ by $w_iw_j$.
Equality~\eqref{eq:cross} persists. If $\tv(P,Q)<\delta$, then by
\eqref{eq:perturb} each normalized factor changes by less than
$(1-u)/2$. The left factors are both greater than $(1+u)/2$ and
the right factors are both smaller, a contradiction.
\end{proof}

\subsection{Short arms on both sides of an edge}

Suppose a site law on a tree has leaf factors $v_i\ge v>0$ and
nonnegative edge weights $d_e\le g_*$ with
\begin{equation}\label{eq:metric}
 D_{ij}(P)=v_iv_j\exp\biggl(-\sum_{e\in[i,j]}d_e\biggr)
 \quad(i\ne j).
\end{equation}
Here $[i,j]$ is the path between leaves $i$ and $j$. Put
$l=e^{-g_*}$ and $h=\lceil\log_2 n\rceil$.

\begin{lemma}\label{lem:arms}
If an internal edge has weight at least $t_*>0$, there are links
connecting each side such that every opposing pair of links satisfies
the hypotheses of Lemma~\ref{lem:gap} with
$s=vl^{h+1}$ and $u=e^{-t_*}$.
\end{lemma}
\begin{proof}
Root each side at its endpoint of the edge. Refine vertices with
more than two children by inserting edges of weight zero. For a
descendant leaf $i$ of a vertex $z$ write
\[
 w_i(z)=v_i\exp\biggl(-\sum_{e\in[z,i]} d_e\biggr).
\]
Moving from child to parent multiplies this weight by a number
in $[l,1]$. For leaves in different children of $z$ we have
$D_{ij}(P)=w_i(z)w_j(z)$.

A rooted subtree on fewer than $2^{d+1}$ leaves has a leaf of depth
at most $d$. At a fork choose the child with fewer leaves, breaking
ties arbitrarily. This child has fewer than $2^d$ leaves, which proves
the assertion by induction, starting from a single leaf at $d=0$.
The resulting leaf has weight at least $vl^d$ at the subtree root.

At every fork choose such a leaf from each child with $d=h$ and join
the chosen leaves by a link. The links connect each side by induction
because a link joins the connected child sets. For a link made at $z$,
take the two factors at $z$, both at least $vl^{h+1}$. They can
only decrease on the way to the root of that side. Every path
between opposite sides crosses the given edge. Thus the cross
determinants are at most $e^{-t_*}$ times the corresponding products
of the chosen factors, proving the claim.
\end{proof}

\subsection{Rounding independent choices}

For each topology let the observation be a fixed function of $J$
independent draws on $r$ letters. A row is the probability vector of
one draw. In a general Markov tree we draw the root and independently
sample one child state for each possible parent state on each edge.
Follow the sampled choices from the root, using the row for the actual
parent state. Unused rows integrate to one. With $n$ leaves there are
at most $2n-3$ edges, so we can pad this representation to
$J=1+r(2n-3)$ draws. Every stochastic input gives a Markov law on
that topology. The fitted model can restrict the input rows in any way.

\begin{lemma}\label{lem:grid}
For any subcollection of $C$ observation maps and any positive
integer $m$, there is a family of at most
$N=C(m+1)^{Jr}$ output laws $Q^+$ on the same maps such that each
output law $Q$ has a member satisfying
\[
 Q(x)\le e^c Q^+(x)\quad\text{for every pattern }x,\qquad c=Jr/m.
\]
\end{lemma}
\begin{proof}
Following the normalized rounding of Tang et al.~\cite{tang}, replace
a probability row $v$ by
\[
 v_i^+=\frac{\lceil m v_i\rceil}{\sum_l\lceil m v_l\rceil}.
\]
The denominator lies between $m$ and $m+r$, so $v_i\le(1+r/m)v_i^+$.
Each integer in the table lies between zero and $m$, giving the stated
cardinality bound. Multiply over the independent draws and sum over
all inputs with output $x$. The total multiplier is at most
$(1+r/m)^J\le e^c$.
\end{proof}

\subsection{A bound for the continuous search}
\begin{proposition}\label{prop:tail}
Suppose~\eqref{eq:metric} holds. Let $\mathcal B$ be the family of
all general Markov laws on candidate trees missing at least one
true internal split of weight at least $t_*>0$. Call these true
splits \emph{protected}.
With $s,u$ as in Lemma~\ref{lem:arms}, put
$\delta=s^2(1-u)/4$. Let $m\ge1$ be an integer,
$N=C(m+1)^{Jr}$ and $c=Jr/m$. If $b+c\le\delta^2/2$, then
\begin{equation}\label{eq:competitive}
 \Prob_P\bigl\{\sup_{Q\in\mathcal B}L_Q\ge e^{-kb}L_P\bigr\}
 \le N\exp(-k\delta^2/4).
\end{equation}
The event is empty when there is no competing topology.
\end{proposition}
\begin{proof}
Lemmas~\ref{lem:links}, \ref{lem:gap} and~\ref{lem:arms} give
$\tv(P,Q)\ge\delta$ for every $Q\in\mathcal B$.
In particular this holds for the rounded laws on those same
topologies in Lemma~\ref{lem:grid}. The likelihood supremum is at
most $e^{kc}$ times the maximum rounded likelihood. Thus the event
in~\eqref{eq:competitive} requires some rounded law $R$ to satisfy
$L_P\le e^{k(b+c)}L_R$.

Write $A=\sum_x\sqrt{P(x)R(x)}$ for the one-site affinity.
Applying Cauchy--Schwarz to
$|\sqrt P-\sqrt R|(\sqrt P+\sqrt R)$ gives
$\tv(P,R)^2\le 1-A^2\le2(1-A)$. On the event for $R$,
$L_P\le e^{k(b+c)/2}\sqrt{L_PL_R}$. Summing over alignments,
and using independence, bounds its probability by
\[
 e^{k(b+c)/2} A^k\le e^{k(b+c)/2-k\delta^2/2}
 \le e^{-k\delta^2/4}.
\]
A union bound proves the assertion. This comparison also works
when some site patterns have zero probability.
\end{proof}

\subsection{Application to binary \texorpdfstring{\JC{}}{Jukes-Cantor} trees}

\begin{proof}[Proof of the main theorem]
For a \JC{} tree the single-edge transition of length $z$ has
eigenvalue $1$ on the constants and $e^{-4z/3}$ on their
orthogonal complement. These matrices multiply by adding lengths.
The root is uniform and the transitions are symmetric, so
$F_{ij}$ is one quarter of the transition along the path from $i$
to $j$. Its absolute determinant is
$4^{-4}\exp(-4\sum_{e\in[i,j]}z_e)$.
Thus~\eqref{eq:metric} holds with $v_i=4^{-2}$ and $d_e=4z_e$.

Suppressing a root of degree two combines the lengths of its two
incident edges. We can take $g_*=8g$ and $t_*=4f$ to cover this
possibility. Every internal edge is then protected. A binary tree
has $n-3$ internal splits. Any different topology misses at least
one, since no tree can have more and the splits determine the tree.
The true topology has score at least $L_P$, so a wrong maximizing
topology implies the event in Proposition~\ref{prop:tail} with $b=0$.

Take $m=\lceil4Jr/\delta^2\rceil$. Then $c\le\delta^2/4$.
For fixed $f,g$ the factor $1-u$ is a positive constant, and
\[
 \delta^{-2}=\frac{16e^{4g_*(h+1)}}{v^4(1-u)^2}
 =O_{f,g}\bigl(n^{4g_*/\log 2}\bigr).
\]
Consequently $m$ is polynomially bounded and $\log N=O_{f,g}(n\log n)$.
It suffices to take
\begin{equation}\label{eq:sample}
 k\ge 4\delta^{-2}\bigl(\log N+\log(2/\varepsilon)\bigr)
\end{equation}
to make the error at most $\varepsilon/2$. This is bounded by a
polynomial depending only on $f,g,\varepsilon$, as required. With
fewer than four leaves the unrooted topology is unique.
\end{proof}

\section{Recovery of individual branches}\label{sec:branches}

\subsection{Paralinear length}
Proposition~\ref{prop:tail} treats each split separately. To apply
it beyond \JC{} trees we need the path formula~\eqref{eq:metric}
in a model where state frequencies can change along an edge.

Let $p_x$ be the marginal vector at vertex $x$, and let
$B_x=\diag(p_x)$. For the true general Markov tree assume positive
vertex marginals and nonsingular edge joint matrices. The
paralinear weight of an edge is
\[
 d_{xy}=-\log\frac{|\det F_{xy}|}
                         {\sqrt{\det B_x\det B_y}}.
\]
We measure $g$ and $t$ in these units for the general Markov
assertion. The definition uses the joint law and is invariant
under rerooting. A directed transition determinant alone can give
a different length.

\begin{proof}[Proof of Theorem~\ref{ext:branches}]
The determinant of a stochastic matrix has absolute value at most
one by the product bound on its row norms. Both $B_x^{-1}F_{xy}$
and $B_y^{-1}F_{xy}^{\mathsf T}$ are stochastic. Their absolute
determinants multiply to $e^{-2d_{xy}}$, so $d_{xy}\ge0$.
Along a path through $y$, conditional independence gives
$F_{xz}=F_{xy} B_y^{-1} F_{yz}$. Taking determinants proves
\eqref{eq:metric} with $v_i=\sqrt{\det B_i}$, as in
\cite{lake,lockhart}. A lower bound $\rho>0$ on the leaf state
probabilities gives $v=\rho^{r/2}$.

Apply Proposition~\ref{prop:tail} with $g_*=g$ and $t_*=t$.
The true score is at least $L_P$ by continuity in the site law,
including when $P$ is a limit of fitted laws. We may close each
fitting family because the full general Markov family on a fixed
topology is compact, being a continuous image of a finite product
of simplices. Formula~\eqref{eq:sample} therefore applies with
the same choice of $m$. Its right side is polynomially bounded
for fixed $r,\rho,g,t,\varepsilon$, independently of all
unprotected lengths. For \JC{} on an unrooted tree take
$g_*=4g$, $t_*=4t$ and $v=4^{-2}$.
\end{proof}

For instance, stationary general time-reversible evolution with
generator $Q$ and stationary probabilities $\pi_i\ge\rho$ gives
$d_e=-z_e\operatorname{tr}Q$. In expected substitution units
$\sum_i\pi_i(-Q_{ii})=1$, so $1\le-\operatorname{tr}Q\le1/\rho$.
Fixed bounds on true lengths translate to uniform paralinear
bounds even when the generator varies across the model class.

\section{Resolving only the supported splits}\label{sec:consensus}

\subsection{Admitting the true tree}
Proposition~\ref{prop:tail} keeps trees missing a long split out of
the consensus calculation. To exclude false splits we must also keep
the true tree in it.

\begin{proposition}\label{prop:over}
With $N,c$ as in Proposition~\ref{prop:tail}, the best likelihood
$L^*$ among all candidate topologies satisfies
\[
 \Prob_P\{L^*>e^W L_P\}\le N e^{kc-W}.
\]
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:grid} to all the topologies. The likelihood
supremum is bounded by $e^{kc}$ times the sum of the rounded
likelihoods. On the displayed event this sum times $e^{kc-W}$
dominates $L_P$. Each rounded likelihood sums to one over all
alignments.
\end{proof}

\begin{proposition}\label{prop:consensus}
Suppose the true topology is a candidate and its fitting closure
contains the true law. Under~\eqref{eq:metric}, if
$W/k+c\le\delta^2/2$, the probability that the consensus loses
a protected split or contains a false one is at most
\[
 N\bigl(e^{-k\delta^2/4}+e^{kc-W}\bigr).
\]
\end{proposition}
\begin{proof}
Outside the event in Proposition~\ref{prop:over} the true tree
qualifies, since its score is at least $L_P$. Hence all shared
splits are true. If a qualifying tree misses a protected split,
its score is at least $e^{-W}L^*\ge e^{-W}L_P$.
Apply Proposition~\ref{prop:tail} with $b=W/k$.
\end{proof}

\begin{lemma}\label{lem:budget}
Let $C\ge1$ be the number of topologies under consideration,
$N=C(k+1)^{Jr}$ and $W=Jr+\log(kN)$. Suppose
\[
 U\ge\max\{1,\log C,Jr,\delta^{-2}\}
 \quad\text{and}\quad k\ge(32U^2)^2.
\]
Then $(W+Jr)/k\le\delta^2/2$ and
$N(e^{-k\delta^2/4}+e^{Jr-W})\le2/k$.
\end{lemma}
\begin{proof}
Since $k+1\le(1+\sqrt k)^2$,
$\log k\le\log(k+1)\le2\sqrt k$. Hence
$\log(kN)\le5U\sqrt k$ and
$W+Jr\le7U\sqrt k$. By assumption $\sqrt k\ge32U^2$
and $U\delta^2\ge1$, so $k\delta^2/4\ge8U\sqrt k$.
Consequently $Ne^{-k\delta^2/4}\le1/k$. The other term is
$1/k$ by the choice of $W$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ext:consensus}]
Take $m=k$ in Proposition~\ref{prop:consensus}, so $kc=Jr$.
Lemmas~\ref{lem:arms} and~\ref{lem:budget} give error at most $2/k$
for the tolerance~\eqref{eq:window} when $k\ge(32U^2)^2$.
The bounds in Theorem~\ref{ext:branches} allow a polynomial choice
of $U$. Increasing the sample threshold to exceed $2/\varepsilon$
gives the required strict guarantee.
\end{proof}

\section{Which tolerances work at fixed tree size?}\label{sec:exact}

\subsection{A local alternative}

To see how an apparent resolution can arise by chance, we compare
samples from an unresolved tree with samples from a nearby refinement.
The following test handles every competing likelihood at once.
Throughout this section $k\ge1$.

\begin{lemma}\label{lem:local}
Let $P,Q$ be positive laws on an alphabet of size $d$, and $\mathcal S$
a nonempty family of laws on it. Suppose
\[
 \sum_y Q(y)^2/P(y)\le1+K/k,\qquad
 k\tv(Q,R)^2\ge8d+2W+2\quad(R\in\mathcal S).
\]
With probability at least $e^{-K}/4$ under $P$,
$L_Q>e^W\sup_{R\in\mathcal S} L_R$.
\end{lemma}
\begin{proof}
Let $N_y$ be the observed frequency count of $y$, and write
$D=\sum_y(N_y-kQ(y))^2/Q(y)$. Under $Q$ the variance of $N_y$
is $kQ(y)(1-Q(y))$ by independence. Thus $\Ex_Q D\le kd$,
so the event $E=\{D\le2kd\}$ has probability at least $1/2$.

For $R\in\mathcal S$, put $a_y=\sqrt{R(y)/Q(y)}$ and let
$A=\sum_y\sqrt{Q(y)R(y)}$ be the affinity. Then
$\sum_y Q(y)(a_y-1)^2=2(1-A)$. Completing a square yields
\begin{align*}
 \sum_y N_y(a_y-1)
 &\le k(A-1)+D/k+\tfrac k4\sum_y Q(y)(a_y-1)^2\\
 &\le D/k-k\tv(Q,R)^2/4.
\end{align*}
The last step uses $1-A\ge\tv(Q,R)^2/2$, as in the proof of
Proposition~\ref{prop:tail}. Multiply
$a_y\le\exp(a_y-1)$ over the observations and square to obtain
$L_R\le\exp(2D/k-k\tv(Q,R)^2/2)L_Q$.
On $E$ the multiplier is at most $e^{-W-1}$ uniformly in $R$.

Finally Cauchy--Schwarz gives
\[
 1/4\le Q^k(E)^2\le P^k(E)\sum_x L_Q(x)^2/L_P(x)
 =P^k(E)\biggl(\sum_y Q(y)^2/P(y)\biggr)^k\le P^k(E)e^K.
\]
\end{proof}

\subsection{Controlling the gain from fitting}
At fixed $n$, the alphabet of site patterns has fixed size. We
can control the gain over the true law by the fluctuations of the
pattern counts themselves. This avoids paying for a grid.

\begin{lemma}\label{lem:fixed}
Suppose $Q$ is positive on an alphabet of size $d$ and $\mathcal M$
is any nonempty family of laws on it. For $W>0$,
\[
 \Prob_Q\{\sup_{R\in\mathcal M}L_R>e^WL_Q\}\le 2d/W .
\]
\end{lemma}
\begin{proof}
For the statistic $D$ in Lemma~\ref{lem:local} we have
$\Ex_Q D\le kd$ and $L_R\le e^{2D/k}L_Q$ simultaneously for
all $R$. Thus the event requires $2D>kW$, and Markov's inequality
gives the bound.
\end{proof}

\subsection{Refining a multifurcation}
\begin{proof}[Proof of Theorem~\ref{ext:exact}]
Set $d=4^n$. Every positive finite \JC{} tree gives positive mass
to all patterns. Apply Lemma~\ref{lem:fixed} with the generating
law and the family of all fits. If $W_k\to\infty$ the true topology
qualifies with probability tending to one. For a star this suffices.

If there are internal edges, use the minimum of their lengths as
$t$ in Theorem~\ref{ext:branches}. The separation $\delta$ is
positive and fixed. Choose a fixed $m$ with $c\le\delta^2/4$.
When $W_k/k\to0$, Proposition~\ref{prop:tail} with $b=W_k/k$
eventually bounds the probability of retaining any tree missing
a true split by $N\exp(-k\delta^2/4)$. Both errors tend to zero.

For necessity, let $P$ be the law of a tree with a vertex of
degree at least four. Divide its incident branches into two groups
of at least two branches each, giving a bipartition $A\mid A^c$
of the leaves. This split is absent since each existing edge lies
in a single incident branch or farther down its subtree.
Root at the vertex and replace it by two vertices separated by
a new branch. Attach the groups to opposite ends. On the new
branch redraw a uniform nucleotide with probability $z$, otherwise
retaining the parental state. For $0<z<1$ its length is
$-\frac34\log(1-z)$. The site law is
\[
 Q_z=(1-z)P+zV,
\]
where $V$ uses independent uniform states at the two vertices.
Take $\mathcal S$ to consist of all laws fitted to topologies
missing $A\mid A^c$.

In each group link all pairs of leaves in distinct incident
subtrees. The links connect the group because every subtree can
reach every other. With $z_i$ the original path length from the
vertex to leaf $i$, the arm factors of $Q_z$ for these links are
$4^{-2}e^{-4z_i}$ and the cross factor is $(1-z)^3$.
Write $s$ for the minimum arm factor over all leaves. By
Lemmas~\ref{lem:links} and~\ref{lem:gap},
\[
 \tv(Q_z,R)\ge s^2(1-(1-z)^3)/4\ge s^2z/4
 \qquad(R\in\mathcal S).
\]
Suppose $W_k\le B$ along a subsequence. Choose $H$ so large that
$(s^2H/4)^2\ge8d+2B+2$. For $k>H^2$ take $z=H/\sqrt k$. Then
\[
 \sum_y\frac{Q_z(y)^2}{P(y)}
 =1+\frac{H^2}{k}\sum_y\frac{(V(y)-P(y))^2}{P(y)}.
\]
By Lemma~\ref{lem:local} with $W=B$, the probability under $P$
that $L_{Q_z}>e^B\sup_{R\in\mathcal S}L_R$ is bounded below by
a positive constant independent of $k$. On this event every
qualifying tree contains the false split $A\mid A^c$.
This proves the necessity of divergence.

Finally, if $W_k\ge bk$ along a subsequence for some $b>0$, choose
a star as $P$ in this construction and choose a \emph{fixed}
$z>0$ small enough that $Q_z(y)\le e^{b/2}P(y)$
for every $y$. Such a choice exists because $P$ is positive and
the alphabet is finite. Under $Q_z$, Lemma~\ref{lem:fixed} gives
\[
 L^*\le e^{bk/2} L_{Q_z}\le e^{bk}L_P
\]
with probability at least $1-4d/(bk)$. Thus the star qualifies
along the subsequence with probability tending to one. The
consensus then loses the internal split of this fixed tree.
\end{proof}

\section{Discussion}

\subsection{Mathematical implications and limitations}
For bounded positive true lengths on binary trees the polynomial
bound holds even though a competing likelihood may approach its
supremum at extreme parameter values. If a true internal edge is
very short, the same proof still protects the other edges.
There is a distinction between agreement on those edges and
accuracy on the entire tree. At a genuine multifurcation, a
sampling fluctuation can justify a spurious resolution by any
fixed amount of log likelihood. The tolerance gives a way to
withhold that resolution.

\subsection{Open questions and promising directions}
Can the logarithmic sample guarantee of Roch and Sly~\cite{rs}
be proved for unrestricted continuous likelihood on short-branch
trees? Counting all rounded laws charges the same cost for
changing one branch and changing many. A more local comparison
would have to control refitting of the shared branches as well
as the likelihood gain on the changed ones.

How narrow can the consensus tolerance be as the number of leaves
grows? The fixed-size characterization leaves open the dependence
on the number of multifurcations. A sharper understanding of the largest
likelihood gain from refining several multifurcations might yield
a tolerance adapted to the tree. It would also be useful to certify
that a practical search has explored enough of the high-likelihood
set to infer a particular split.

\subsection{AI usage}
The-Anh Vu-Le directed the research. AI tools were used for the
mathematical arguments, exposition, code and Lean proofs. Separate AI reviews examined the source
question, related work, the proofs and the formal statements.
No human verification of the mathematics is claimed.

\subsection{Lean formalization}
The Lean library~\cite{lean} proves the split test for compatible
split systems and the construction of short links by induction on
rooted sides satisfying the leaf, edge and fork identities.
The statistical results take a finite family of observation maps
on independent draws, with the stated cross factorizations on
undisplayed quartets. Lean proves the determinant perturbation and
separation, the finite cover, the bounds on suprema, the polynomial
threshold and the consensus guarantee. For fixed tree size Lean
proves the residual estimate, the overfit bound and the change of law for a separated reset mixture.

The representation of Markov trees by these maps and identities,
the topology count, root suppression, the translation of length
bounds to the polynomial parameters and the application to the
mixture obtained by refining a vertex are on paper, as are the subsequence
arguments for Theorem~\ref{ext:exact}. The formal consensus result
controls admission of the true topology and inclusion of the
protected splits. Its interpretation by tree contractions is
combinatorial.

\end{document}